\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}
\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{gp22m}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{gp22m}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}

\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}
\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{gp22m}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{gp22m}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{gp22m}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{gp22m}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\newif\if@gp@fixedwide
\newcommand{\bodypassage}{\par\newpage\global\@gp@fixedwidetrue}
\newcommand{\notepassage}[1]{\par\newpage\global\@gp@fixedwidefalse}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \if@gp@fixedwide\@gp@wantwidetrue\fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}% (\prevgraf reads as 0 inside \write)
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@AD14\endcsname{%
  Mich\`ele Audin and Mihai Damian.
  \href{https://doi.org/10.1007/978-1-4471-5496-9}{\emph{Morse theory and Floer homology}}.
  Universitext, Springer, London, 2014.}
\expandafter\def\csname paper@CM12\endcsname{%
  Attilio Cucchieri and Tereza Mendes.
  \href{https://arxiv.org/abs/1204.0216}{\emph{Minimal Landau background gauge on the lattice}}.
  Phys. Rev.~D \textbf{86} (2012), 071503. arXiv:1204.0216.}
\expandafter\def\csname paper@Fa02\endcsname{%
  Michael Farber.
  \href{https://arxiv.org/abs/math/0006085}{\emph{Topology of billiard problems, II}}.
  Duke Math.~J. \textbf{115} (2002), 587--621. arXiv:math/0006085.}
\expandafter\def\csname paper@CDHP25\endcsname{%
  Colin Crowley, Galen Dorpalen-Barry, Andr\'e Henriques and Nicholas Proudfoot.
  \href{https://arxiv.org/abs/2502.12768}{\emph{The geometry of zonotopal algebras I: cohomology of graphical configuration spaces}}.
  arXiv:2502.12768 (2025).}
\expandafter\def\csname paper@St25\endcsname{%
  Maximilian Stegemeyer.
  \href{https://arxiv.org/abs/2503.21348}{\emph{Extensions of the loop product and coproduct, the space of antipodal paths and resonances of closed geodesics}}.
  arXiv:2503.21348 (2025).}
\expandafter\def\csname paper@Vi88\endcsname{%
  Claude Viterbo.
  \href{http://www.numdam.org/item?id=AIHPC_1988__5_3_221_0}{\emph{Indice de Morse des points critiques obtenus par minimax}}.
  Ann. Inst. H.~Poincar\'e Anal. Non Lin\'eaire \textbf{5} (1988), 221--225.}
\expandafter\def\csname paper@BJJ83\endcsname{%
  Jean-Claude Bermond, Bill Jackson and Fran\c{c}ois Jaeger.
  \href{https://doi.org/10.1016/0095-8956(83)90056-4}{\emph{Shortest coverings of graphs with cycles}}.
  J.~Combin. Theory Ser.~B \textbf{35} (1983), 297--308.}
\expandafter\def\csname paper@Di08\endcsname{%
  Tammo tom Dieck.
  \href{https://doi.org/10.4171/048}{\emph{Algebraic topology}}.
  EMS Textbooks in Mathematics, European Mathematical Society, Z\"urich, 2008.}
\expandafter\def\csname paper@GKMRR25\endcsname{%
  Luk\'a\v{s} G\'aborik, Sascha Kurz, Giuseppe Mazzuoccolo, Jozef Rajn\'ik and Florian Rieg.
  \href{https://arxiv.org/abs/2510.22234}{\emph{Manhattan and Chebyshev flows}}.
  arXiv:2510.22234 (2025).}
\expandafter\def\csname paper@HMM26\endcsname{%
  Hussein Houdrouge, Bobby Miraftab and Pat Morin.
  \href{https://arxiv.org/abs/2602.21526}{\emph{2-dimensional unit vector flows}}.
  arXiv:2602.21526 (2026).}
\expandafter\def\csname paper@Ja07\endcsname{%
  Kamal Jain.
  \href{https://www.openproblemgarden.org/op/unit_vector_flows}{\emph{Unit vector flows}}.
  Open Problem Garden (2007).}
\expandafter\def\csname paper@LLLS26a\endcsname{%
  Chenxing Li, Jiaao Li, Rong Luo and Bo Su.
  \href{https://arxiv.org/abs/2601.12036}{\emph{High-dimensional $p$-normed flows}}.
  arXiv:2601.12036 (2026).}
\expandafter\def\csname paper@LLLS26b\endcsname{%
  Chenxing Li, Jiaao Li, Rong Luo and Bo Su.
  \href{https://arxiv.org/abs/2608.18725}{\emph{Reduction operations and structural characterizations of $S^1$-flows in graphs}}.
  arXiv:2608.18725 (2026).}
\expandafter\def\csname paper@MMRT23\endcsname{%
  Davide Mattiolo, Giuseppe Mazzuoccolo, Jozef Rajn\'ik and Gloria Tabarelli.
  \href{https://doi.org/10.1007/s40879-023-00694-1}{\emph{On $d$-dimensional nowhere-zero $r$-flows on a graph}}.
  Eur.~J.~Math. \textbf{9} (2023), Article~101.}
\expandafter\def\csname paper@MMRT26\endcsname{%
  Davide Mattiolo, Giuseppe Mazzuoccolo, Jozef Rajn\'ik and Gloria Tabarelli.
  \href{https://ajc.maths.uq.edu.au/pdf/94/ajc_v94_p376.pdf}{\emph{Geometric description of $d$-dimensional flows of a graph}}.
  Australas.~J.~Combin. \textbf{94} (2026), 376--384.}
\expandafter\def\csname paper@Th14\endcsname{%
  Carsten Thomassen.
  \href{https://doi.org/10.1016/j.jctb.2014.02.012}{\emph{Group flow, complex flow, unit vector flow, and the $(2+\varepsilon)$-flow conjecture}}.
  J.~Combin. Theory Ser.~B \textbf{108} (2014), 81--91.}
\expandafter\def\csname paper@Ul26a\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2611.01495v5}{\emph{Graph Puzzles II.2-preview: $S^2$-flows on bridgeless graphs}}.
  Hexagon preprint 2611.01495v5 (2026).}
\expandafter\def\csname paper@Ul26b\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2612.10964v1}{\emph{Graph Puzzles II.2-preview: $S^2$-flows on bridgeless graphs (unfurled edition)}}.
  Hexagon preprint 2612.10964v1 (2026).}
\expandafter\def\csname paper@WCLZ15\endcsname{%
  Yi Wang, Jian Cheng, Rong Luo and Cun-Quan Zhang.
  \href{https://doi.org/10.1137/151006329}{\emph{Vector flows and integer flows}}.
  SIAM J.~Discrete Math. \textbf{29} (2015), 2166--2178.}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\TT}{\mathbb T}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\crefname{equation}{}{}
\allowdisplaybreaks[2]

\title[Graph Puzzles II.2-preview: S2-flows on bridgeless graphs (Morse edition)]%
  {Graph Puzzles II.2-preview:\\ \texorpdfstring{$S^2$}{S2}-flows on bridgeless graphs \mbox{(Morse edition)}}
\author{Nikolay Ulyanov}
\date{5 January 2027}
\hypersetup{
  pdftitle={Graph Puzzles II.2-preview: S2-flows on bridgeless graphs (Morse edition)},
  pdfauthor={Nikolay Ulyanov},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
An $S^2$-flow on a graph is a flow whose values are unit vectors in $\R^3$.
We give a proof by finite-dimensional Morse theory of Jain's conjecture that
every bridgeless graph has an $S^2$-flow; the earlier proofs use Lagrangian
Floer theory. Every edge of the graph is replaced by a long path, the
vertices of the resulting graph are labelled by unit quaternions, and the
energy of a labelling is the sum of $1-p\cdot q$ over the pairs $p$, $q$ of
labels of adjacent vertices. A critical point of the energy yields a flow
with values in $\R^3$ that is constant along every path. A family of
labellings in which every path runs through a chain of semicircles with
independent directions represents a nonzero homology class of a sublevel set
of the energy. This gives a critical point of small energy at which the
Hessian has many nonpositive eigenvalues. The energy gives an upper bound
on the sum of squared lengths, and the eigenvalue count gives a lower
bound on the sum of lengths. After a common rescaling, all lengths tend
to one as the paths grow. The proof allows a prescribed rotation of the
value of each edge at its head.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:intro}

\narrowmeasure
Jain \bothcite{Ja07} conjectured that every bridgeless graph has a flow
whose values are unit vectors in $\R^3$. The conjecture was proved in
\bothcite{Ul26a} by Lagrangian Floer theory, and \bothcite{Ul26b} gives a
second proof by a count of pseudoholomorphic strips. Chengxing Li, Jiaao Li, Bo Su and Zhengyi Zhou independently found a
proof by Lagrangian Floer theory (Jiaao Li and Rong Luo, private
communication). We prove it by
finite-dimensional Morse theory. All graphs considered are finite and may
have loops and parallel edges. Fix an orientation of a graph $G=(V,E)$, and let
$S^d=\{x\in\R^{d+1}:\norm{x}=1\}$ be the unit sphere of dimension $d$. An
\emph{$S^d$-flow} on $G$, also called a unit vector flow, is a map
$x:E\to S^d$ that satisfies the conservation equation
\begin{equation}\label{eq:kirchhoff}
  \sum_{e\text{ out of }v}x(e)-\sum_{e\text{ into }v}x(e)=0
\end{equation}
at every vertex $v\in V$; a loop at $v$ occurs in both sums. Reversing an
edge and negating its value preserves \eqref{eq:kirchhoff}, so the existence
of an $S^d$-flow is independent of the orientation.

\Needspace{5\baselineskip}
In these terms the conjecture of Jain reads as follows.

\begin{conjecture}[Jain {\citep{Ja07}}]\label{conj:jain}
Every bridgeless graph has an $S^2$-flow.
\end{conjecture}

\Needspace{5\baselineskip}
It is now the following theorem, of which we give a new proof.

\begin{theorem}[{\citep{Ul26a}}]\label{thm:main}
Every bridgeless graph has an $S^2$-flow.
\end{theorem}

Proposition~3 of Thomassen \bothcite{Th14} gives a flow with values in a
set of six vectors of length $\sqrt2$ in $\R^3$, and hence an $S^2$-flow,
on every graph that is the union of three even subgraphs such that each
edge lies in exactly two of them; among the cubic graphs these are the
graphs with a proper $3$-edge-colouring. By the proof of Proposition~6 of Bermond,
Jackson and Jaeger \bothcite{BJJ83}, every bridgeless graph has seven even
subgraphs such that each edge lies in exactly four of them, and Thomassen
\citep[p.~89]{Th14} notes that this gives an $S^6$-flow on every bridgeless
graph. The proofs of \Cref{thm:main} in
\citep{Ul26a} and \citep{Ul26b} reduce it to loopless cubic graphs. For
such a graph the $S^2$-flows are the intersection points of two Lagrangian
submanifolds of a product of two-spheres. That the two submanifolds meet
follows in \citep{Ul26a} from the nonvanishing of a Floer cohomology group
of the pair, and in \citep{Ul26b} from a count of pseudoholomorphic strips
with weights in a field of characteristic two. The proof given here treats
all vertex degrees alike. Its topological ingredients are the degree of a
map between closed oriented manifolds, for which we refer to the book \bothcite{Di08} of tom Dieck, and the two
theorems on the sublevel sets of a Morse function between and across
critical values, for which we refer to the book \bothcite{AD14} of Audin
and Damian.

The same proof gives a version of \Cref{thm:main} in which the value of each
edge is rotated at the head of the edge. Let $G=(V,E)$ be a graph with an
orientation, and let a rotation $R_e\in\SO(3)$ be given for every edge
$e\in E$. We consider maps $x:E\to\R^3$ that satisfy
\begin{equation}\label{eq:rotated}
  \sum_{e\text{ out of }v}x(e)-\sum_{e\text{ into }v}R_ex(e)=0
\end{equation}
at every vertex $v\in V$; a loop $e$ at $v$ contributes $x(e)-R_ex(e)$. The rotation theorem follows from Lemma~2.1 and
Corollary~6.1 of \citep{Ul26a}. We give a direct Morse-theoretic proof of
the following result.

\begin{theorem}\label{thm:rot}
Let $G=(V,E)$ be a bridgeless graph with an orientation, and let
$R_e\in\SO(3)$ for every $e\in E$. Then there are unit vectors $x(e)\in S^2$,
$e\in E$, that satisfy \eqref{eq:rotated} at every vertex $v\in V$.
\end{theorem}

To deduce this from the cubic case, omit isolated vertices and replace
each vertex of degree $d$ by a cycle of length $d$, using a digon for
$d=2$. Attach the $d$ incidences to distinct vertices of the cycle,
including the two incidences of any loop. The resulting graph is loopless
and cubic. It is bridgeless since each new edge lies on its cycle and
each old edge lies on a cycle lifted from $G$. Give the new edges the
identity rotation and keep the prescribed rotations on the old edges.
Apply Corollary~6.1 of \citep{Ul26a} and sum the equations round each
new cycle. The new terms cancel, leaving \eqref{eq:rotated} even for loops.

\Cref{thm:main} is the case of \Cref{thm:rot} in which every $R_e$ is the
identity. The group $\SO(3)$ cannot be replaced by the orthogonal group in
\Cref{thm:rot}, as the graph with two vertices and three parallel edges
shows \citep[Section~6.1]{Ul26a}. Reversing an edge $e$ and replacing $R_e$
by $R_e^{-1}$ and $x(e)$ by $-R_ex(e)$ preserves \eqref{eq:rotated}. It
therefore suffices to prove \Cref{thm:rot} for one orientation of $G$, and
we may treat the components of $G$ separately.

\subsection*{Related work}

Houdrouge, Miraftab and Morin \bothcite[-4.8cm]{HMM26} characterise the cubic
graphs with an $S^2$-flow by immersions in the sphere that map edges to arcs of great circles and in
which the three edges at each vertex meet at equal angles. They construct
$S^2$-flows on the Petersen graph and on a family that contains many
generalised Petersen graphs, and they show that the class of cubic graphs
with an $S^2$-flow is closed under a composition operation. Wang, Cheng,
Luo and Zhang \bothcite[-5.15cm]{WCLZ15} prove that a graph with an $S^1$-flow of
rank at most $2$ has a nowhere-zero $3$-flow. Li, Li, Luo and Su
\bothcite[-3.15cm]{LLLS26b} develop reduction operations for $S^1$-flows and
characterise the graphs with an $S^1$-flow in two classes of graphs.

Mattiolo, Mazzuoccolo, Rajn\'ik and Tabarelli \bothcite[-1.85cm]{MMRT23} introduce
$d$-dimensional nowhere-zero $r$-flows, which are flows with values in
$\R^d$ of Euclidean norm in $[1,r-1]$, and the $d$-dimensional flow number
$\phi_d(G)$, the infimum of the numbers $r\ge2$ for which $G$ has such a
flow. In \bothcite[-1.05cm]{MMRT26} the same authors describe the flows that come
from cycle double covers. G\'aborik, Kurz, Mazzuoccolo, Rajn\'ik and Rieg
\bothcite{GKMRR25} study the analogous flow numbers for the Manhattan and
Chebyshev norms. Li, Li, Luo and Su \bothcite{LLLS26a} treat $p$-norms in
every dimension and prove that $\phi_3(G)\le1+\sqrt2$ for every bridgeless
graph $G$. By \Cref{thm:main}, $\phi_d(G)=2$ for every bridgeless graph $G$
and every $d\ge3$.

\Needspace{5\baselineskip}
\bodypassage
\subsection*{Outline of the proof}

Let $G$ be connected with $n$ vertices and $m\ge1$ edges. For an even integer $k\ge2$ we replace every edge of $G$ by a path with $N=16mk^2$ edges and
label the vertices of the resulting graph by unit quaternions, that is, by
points of $S^3$. The energy $E$ of a labelling is the sum of $1-p\cdot q$
over the pairs $p$, $q$ of labels of adjacent vertices, where the label at
the head of each edge $e$ of $G$ is first transformed by a rotation of $S^3$
that fixes the point $1$ and acts on the imaginary quaternions as
$R_e^{-1}$. At a critical point of $E$ the sum of the labels of the
neighbours of every vertex, transformed in this way, is a real multiple of
the label of the vertex.

At such a point the imaginary parts of the quaternions $\bar pq$, taken
over the pairs of consecutive labels $p$, $q$ along a path, coincide, and
the resulting vectors $y(e)\in\R^3$, one for each edge $e$ of $G$, satisfy
\eqref{eq:rotated} (\Cref{lem:flow}). If the energy is less than $1/2$, along the path of $e$ the labels
advance on a great circle by a constant angle $\theta_e$, and
$\abs{y(e)}=\sin\theta_e$. Put $a=\pi/(16mk)$, and let $E_0$ be the energy
of a labelling in which all consecutive labels enclose the angle $a$. The
vectors $y(e)/a$ are close to unit vectors if the critical point has two
properties: its energy is at most $E_0$, and the Hessian of $E$ at it has
at least $2km$ nonpositive eigenvalues. The first property bounds
$\sum_e\sin^2\theta_e$ from above.
For the second, the Hessian decomposes along the paths once the labels of
the vertices of $G$ are fixed, and on the path of $e$ the number of its
nonpositive eigenvalues is twice the number of multiples of $\pi$ in the
interval $(0,N\theta_e]$.
The second property therefore bounds $\sum_e\theta_e$ from below. The two bounds give
$\sum_e(\abs{y(e)}/a-1)^2<(3n+1)/k$ (\Cref{prop:lengths}), and a limit over
$k$ proves \Cref{thm:rot}.

The critical point comes from a family of labellings parametrised by a
product of $km$ two-spheres. In a member of the family every vertex of $G$
has the label $1$, and the labels along each path run through $k$
semicircles between $1$ and $-1$, each in a direction $u\in S^2$ of its own.
All members have energy $E_0$. To see that the family is homologically
nontrivial among the labellings of energy less than $1$, we use a closed
walk in $G$ that traverses every edge, and each edge only in its direction.
A labelling of energy less than $1$ turns this walk into a closed curve in
$S^3$, and the evaluation of the curve at $km$ independent times is a map to
$(S^3)^{km}$. On the family this map has nonzero degree
(\Cref{lem:degree}). Consequently the family represents a nonzero homology
class of dimension $2km$ in every sublevel set that contains it and consists
of labellings of energy less than $1$, and Morse theory provides a critical
point with the two properties (\Cref{prop:critical}).

\Cref{sec:prelim} recalls the quaternions and constructs the closed walk.
\Cref{sec:labellings} introduces the energy and the vectors $y(e)$, and
\Cref{sec:small} proves the estimate for the lengths. \Cref{sec:family}
computes the degree, and \Cref{sec:morse} completes the proofs of
\Cref{thm:main,thm:rot}.

\Needspace{6\baselineskip}
\section{Quaternions and a closed walk}\label{sec:prelim}

We identify $\R^4$ with the algebra $\HH$ of quaternions and $\R^3$ with the
space of imaginary quaternions. A quaternion is a sum $p=s+u$ with
$s=\re p\in\R$ and $u=\im p\in\R^3$, and
\[
  (s+u)(t+v)=(st-u\cdot v)+(sv+tu+u\times v).
\]
The conjugate of $p=s+u$ is $\bar p=s-u$. It satisfies
$\overline{pq}=\bar q\,\bar p$ and $\bar pp=\abs{p}^2$, and the Euclidean
inner product of $\R^4$ is $p\cdot q=\re(\bar pq)$. The unit quaternions
form the sphere $S^3$, and $S^2=S^3\cap\R^3$. For $p,q\in\HH$ we put
\[
  J(p,q)=\im(\bar pq)\in\R^3.
\]
The following lemma collects the properties of $J$ that we use.

\begin{lemma}\label{lem:quat}
Let $p,q\in\HH$.
\begin{enumerate}
\item The map $J$ is bilinear over $\R$, and $J(q,p)=-J(p,q)$. Moreover
$J(p,tp)=0$ for every $t\in\R$.
\item $\abs{J(p,q)}^2=\abs{p}^2\abs{q}^2-(p\cdot q)^2$.
\item For a unit quaternion $g$, the map $c_g:\HH\to\HH$, $c_g(p)=gp\bar g$,
is linear and orthogonal, fixes $1$, maps $\R^3$ to itself, and satisfies
$J(c_g(p),c_g(q))=c_g(J(p,q))$.
\item For $n\in S^2$ and $\varphi\in\R$, the restriction of $c_g$ with
$g=\cos\varphi+n\sin\varphi$ to $\R^3$ is the rotation about the axis $n$ by
the angle $2\varphi$. Every element of $\SO(3)$ arises in this way.
\end{enumerate}
\end{lemma}

\begin{proof}
The product of quaternions is bilinear, the quaternion $\bar qp$ is the
conjugate of $\bar pq$, and $\bar p(tp)$ is real. This gives (i). Since $\abs{\bar pq}=\abs{p}\abs{q}$ and
$\re(\bar pq)=p\cdot q$, (ii) follows. For (iii), $\abs{gp\bar g}=\abs{p}$,
so $c_g$ is orthogonal, and $c_g(1)=1$, so $c_g$ preserves the orthogonal
complement $\R^3$ of $1$ and commutes with $\re$ and $\im$. As
$\overline{c_g(p)}\,c_g(q)=g\bar p\bar gg q\bar g=c_g(\bar pq)$, we obtain
$J(c_g(p),c_g(q))=c_g(J(p,q))$. Statement (iv) is classical.
\end{proof}

For every edge $e$ we fix $n_e\in S^2$ and $\varphi_e\in[0,\pi]$ such that
$R_e$ is the rotation about $n_e$ by the angle $2\varphi_e$, and for
$\tau\in[0,1]$ we put
\[
  g_e^\tau=\cos(\tau\varphi_e)+n_e\sin(\tau\varphi_e),\qquad
  U_e^\tau(p)=\overline{g_e^\tau}\,p\,g_e^\tau,\qquad U_e=U_e^1.
\]
By \Cref{lem:quat}(iii), every $U_e^\tau$ is an orthogonal map of $\HH$ that
fixes $1$, it depends continuously on $\tau$, and $U_e^0=\id$. The inverse
of $U_e$ is $c_g$ with $g=g_e^1$, which restricts to $R_e$ on $\R^3$. Hence
\begin{equation}\label{eq:Jrot}
  J(U_e^{-1}p,U_e^{-1}q)=R_eJ(p,q)\qquad(p,q\in\HH).
\end{equation}

\Needspace{5\baselineskip}
A \emph{circuit} is a connected $2$-regular subgraph; a loop with its vertex
is a circuit. The next lemma provides the closed walk that is used in the
topological part of the proof.

\begin{lemma}\label{lem:walk}
Let $G$ be a connected bridgeless graph with at least one edge. Then $G$ has
an orientation and a closed walk that traverses every edge at least once
and every edge only in its direction.
\end{lemma}

\begin{proof}
Every edge of a bridgeless graph lies on a circuit. Fix an orientation of
$G$, choose circuits $C_1,\dots,C_r$ whose union contains all edges, and
choose a direction of traversal for each of them. Let
$\chi_i\in\{0,1,-1\}^E$ have the value $1$ on the edges that $C_i$
traverses forwards, $-1$ on those it traverses backwards, and $0$
elsewhere. Every $\chi_i$ satisfies \eqref{eq:kirchhoff} at every vertex,
and so does $c=\sum_{i=1}^r2^{i-1}\chi_i$. If $i$ is the largest index with
$e\in C_i$, then $\abs{c(e)}\ge2^{i-1}-\sum_{j<i}2^{j-1}=1$. Reversing the
edges $e$ with $c(e)<0$ and changing the sign of $c$ on them, we obtain an
orientation of $G$ and a map $c:E\to\{1,2,\dots\}$ that satisfies
\eqref{eq:kirchhoff}. The directed graph that has $c(e)$ parallel copies of
every edge $e$ is connected, and at each of its vertices the in-degree
equals the out-degree. It therefore has an Euler tour, which is a closed
walk in $G$ that traverses every edge $e$ exactly $c(e)$ times, always in
the direction of $e$.
\end{proof}

\Needspace{6\baselineskip}
\section{Labellings of a subdivided graph}\label{sec:labellings}

Throughout \Cref{sec:labellings,sec:small,sec:family,sec:morse}, $G=(V,E)$
is a connected bridgeless graph with $n$ vertices and $m\ge1$ edges,
oriented as in \Cref{lem:walk}, and $W=(e_1,\dots,e_L)$ is the closed walk
of that lemma, so that the head of $e_i$ is the tail of $e_{i+1}$ for
$i<L$ and the head of $e_L$ is the tail of $e_1$. We write $c(e)\ge1$ for
the number of indices $i$ with $e_i=e$. Rotations $R_e\in\SO(3)$, $e\in E$,
are given, and $U_e^\tau$ and $U_e$ are the maps of \Cref{sec:prelim}. We
fix an even integer $k\ge2$ and put
\begin{equation}\label{eq:param}
  K=km,\qquad N=16mk^2,\qquad a=\frac{\pi}{16mk},\qquad\text{so that}\quad
  Na=k\pi.
\end{equation}

Let $G_N$ be the graph obtained from $G$ by replacing every edge $e$, from
$v$ to $w$ say, by a path $x_{e,0}=v,x_{e,1},\dots,x_{e,N}=w$ with $N$ edges
and $N-1$ new vertices; for a loop this path is closed. Let $V_N$ be the
vertex set of $G_N$. A \emph{labelling} is a point $q=(q_i)_{i\in V_N}$ of
the compact manifold $M=(S^3)^{V_N}$. For an edge $e$ of $G$ from $v$ to $w$
we define the \emph{labels along $e$} by
\[
  \ell_{e,0}=q_v,\qquad \ell_{e,j}=q_{x_{e,j}}\quad(1\le j\le N-1),\qquad
  \ell_{e,N}=U_eq_w,
\]
and the \emph{energy} of $q$ is
\begin{equation}\label{eq:energy}
  E(q)=\sum_{e\in E}\sum_{j=0}^{N-1}\bigl(1-\ell_{e,j}\cdot\ell_{e,j+1}\bigr).
\end{equation}
Every summand lies in $[0,2]$. The labels along $e$ are defined by the same
formulas for every $q$ in the vector space $\HH^{V_N}$, on which we use the
inner product $\inner{q}{q'}=\sum_iq_i\cdot q'_i$, and they depend linearly
on $q$. Let $A$ be the linear map of $\HH^{V_N}$ given by
\begin{equation}\label{eq:A}
\begin{aligned}
  (Aq)_{x_{e,j}}&=\ell_{e,j-1}+\ell_{e,j+1}\qquad(1\le j\le N-1),\\
  (Aq)_v&=\sum_{e\text{ out of }v}\ell_{e,1}+\sum_{e\text{ into }v}U_e^{-1}\ell_{e,N-1}
\end{aligned}
\end{equation}
for $e\in E$ and $v\in V$. Since
$\ell_{e,N-1}\cdot U_eq'_w=U_e^{-1}\ell_{e,N-1}\cdot q'_w$, we have
\[
  \inner{Aq}{q'}=\sum_{e\in E}\sum_{j=0}^{N-1}
  \bigl(\ell_{e,j}\cdot\ell'_{e,j+1}+\ell'_{e,j}\cdot\ell_{e,j+1}\bigr)
\]
for all $q,q'\in\HH^{V_N}$, where $\ell'_{e,j}$ are the labels of $q'$ along
$e$. Thus $A$ is symmetric, and
\begin{equation}\label{eq:EA}
  E(q)=mN-\tfrac12\inner{Aq}{q}\qquad(q\in M).
\end{equation}
We call a labelling $q$ \emph{balanced} if for every $i\in V_N$ there is a
real number $t_i$ with $(Aq)_i=t_iq_i$; then $t_i=(Aq)_i\cdot q_i$. The
tangent space of $M$ at $q$ is
$T_qM=\{h\in\HH^{V_N}:h_i\cdot q_i=0\text{ for all }i\in V_N\}$.

\Needspace{4\baselineskip}
The first lemma describes the critical points of $E$ and the Hessian at
them.

\begin{lemma}\label{lem:crit}
\begin{enumerate}
\item A labelling is a critical point of $E$ if and only if it is balanced.
\item The Hessian of $E$ at a balanced labelling $q$ is the quadratic form
\begin{equation}\label{eq:Q}
  Q_q(h)=\sum_{i\in V_N}t_i\abs{h_i}^2-\inner{Ah}{h}\qquad(h\in T_qM).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $q\in M$ and $h\in T_qM$, and let $\gamma$ be the curve in $M$ with
$\gamma(s)_i=q_i\cos(s\abs{h_i})+h_i\sin(s\abs{h_i})/\abs{h_i}$ if
$h_i\ne0$ and $\gamma(s)_i=q_i$ otherwise. Then $\gamma(0)=q$,
$\gamma'(0)=h$ and $\gamma''(0)_i=-\abs{h_i}^2q_i$. By \eqref{eq:EA} and the
symmetry of $A$,
\begin{align*}
  \frac{d}{ds}E(\gamma(s))&=-\inner{A\gamma(s)}{\gamma'(s)},\\
  \frac{d^2}{ds^2}E(\gamma(s))&=-\inner{A\gamma'(s)}{\gamma'(s)}
  -\inner{A\gamma(s)}{\gamma''(s)}.
\end{align*}
At $s=0$ the first derivative is $-\sum_i(Aq)_i\cdot h_i$. It vanishes for
all $h\in T_qM$ if and only if every $(Aq)_i$ is orthogonal to the
orthogonal complement of $q_i$, that is, a real multiple of $q_i$. This
proves (i). If $q$ is balanced, the second derivative at $s=0$ is
$-\inner{Ah}{h}+\sum_i\abs{h_i}^2(Aq)_i\cdot q_i=Q_q(h)$. At a critical
point the second derivative of a function along a curve is the value of the
Hessian at the velocity of the curve, which proves (ii).
\end{proof}

For a balanced labelling $q$ we write $\nu(q)$ for the largest dimension of
a linear subspace of $T_qM$ on which $Q_q\le0$. It is the number of
nonpositive eigenvalues of the Hessian of $E$ at $q$, counted with
multiplicity. The next lemma turns a balanced labelling into a solution of
\eqref{eq:rotated} in vectors of arbitrary length.

\begin{lemma}\label{lem:flow}
Let $q$ be a balanced labelling. For every edge $e\in E$ the vector
$J(\ell_{e,j},\ell_{e,j+1})\in\R^3$ is the same for all $j$ with
$0\le j\le N-1$. If $y(e)$ denotes this vector, then $y:E\to\R^3$ satisfies
\eqref{eq:rotated} at every vertex of $G$.
\end{lemma}

\begin{proof}
Let $1\le j\le N-1$ and $i=x_{e,j}$. By \eqref{eq:A} and
\Cref{lem:quat}(i),
\[
  0=J(q_i,t_iq_i)=J(\ell_{e,j},\ell_{e,j-1})+J(\ell_{e,j},\ell_{e,j+1}),
\]
so that $J(\ell_{e,j-1},\ell_{e,j})=J(\ell_{e,j},\ell_{e,j+1})$.

\Needspace{7\baselineskip}
Now let
$v\in V$. Then
\[
  0=J(q_v,t_vq_v)=\sum_{e\text{ out of }v}J(q_v,\ell_{e,1})
  +\sum_{e\text{ into }v}J(q_v,U_e^{-1}\ell_{e,N-1}).
\]
For an edge $e$ out of $v$ we have $q_v=\ell_{e,0}$, and its term is
$y(e)$. For an edge $e$ into $v$ we have $q_v=U_e^{-1}\ell_{e,N}$, and by
\eqref{eq:Jrot} its term is
$R_eJ(\ell_{e,N},\ell_{e,N-1})=-R_ey(e)$.
\end{proof}

\notepassage{5}
\Needspace{10\baselineskip}
The unit quaternions form the group $\mathrm{SU}(2)$, and for $R_e=\id$
the energy \eqref{eq:energy} is the sum of $1-p\cdot q$ over the pairs $p$,
$q$ of labels of adjacent vertices of $G_N$. On a periodic lattice in place
of $G_N$ this sum is, up to a constant factor and an additive constant, the
functional that is minimised to fix the Landau gauge in lattice gauge
theory when all link variables are the identity, see (36) of Cucchieri and
Mendes \bothcite[3.35cm]{CM12}. With the rotations $R_e$ the energy has the form of
their functional (34) for the Landau background gauge, and their condition
(38) for a stationary point reads as the conservation equation of
\Cref{lem:flow}.

\Needspace{6\baselineskip}
\section{Balanced labellings of small energy}\label{sec:small}

Let
\[
  E_0=mN(1-\cos a)
\]
be the energy of a labelling in which all consecutive labels along all
edges enclose the angle $a$. Since $1-\cos a\le a^2/2$ and $Na=k\pi$,
\begin{equation}\label{eq:E0}
  E_0\le\frac{mNa^2}{2}=\frac{mk\pi a}{2}=\frac{\pi^2}{32}<\frac12.
\end{equation}

\Needspace{6\baselineskip}
The first lemma shows that a balanced labelling of small energy advances
along every edge by a constant angle on a great circle.

\begin{lemma}\label{lem:shape}
Let $q$ be a balanced labelling with $E(q)<\frac12$. For every edge
$e\in E$ there are an angle $\theta_e\in[0,\pi/3)$ and orthonormal vectors
$p_e,r_e\in\HH$ such that
\[
  \ell_{e,j}=p_e\cos(j\theta_e)+r_e\sin(j\theta_e)\qquad(0\le j\le N),
\]
and $t_{x_{e,j}}=2\cos\theta_e$ for $1\le j\le N-1$. Consequently
$E(q)=N\sum_{e\in E}(1-\cos\theta_e)$, and the vectors of \Cref{lem:flow}
have length $\abs{y(e)}=\sin\theta_e$.
\end{lemma}

\begin{proof}
All summands of \eqref{eq:energy} are nonnegative, so each is less than
$\frac12$ and $\ell_{e,j}\cdot\ell_{e,j+1}>\frac12$ for all $e$ and $j$.
Fix $e$ and write $\ell_j=\ell_{e,j}$. For $1\le j\le N-1$ and
$t=t_{x_{e,j}}$ we have $\ell_{j-1}+\ell_{j+1}=t\ell_j$ by \eqref{eq:A},
hence $t=\ell_j\cdot\ell_{j-1}+\ell_j\cdot\ell_{j+1}>1$. Taking the norm of
$\ell_{j+1}=t\ell_j-\ell_{j-1}$ gives $1=t^2-2t\,\ell_j\cdot\ell_{j-1}+1$,
so $t=2\ell_j\cdot\ell_{j-1}$, and in the same way
$t=2\ell_j\cdot\ell_{j+1}$. Therefore $\ell_j\cdot\ell_{j+1}$ has the same
value for $0\le j\le N-1$. This value is $\cos\theta_e$ for a unique
$\theta_e\in[0,\pi/3)$, and
\[
  \ell_{j+1}=2\cos\theta_e\,\ell_j-\ell_{j-1}\qquad(1\le j\le N-1).
\]
Put $p_e=\ell_0$. If $\theta_e>0$, put
$r_e=(\ell_1-\ell_0\cos\theta_e)/\sin\theta_e$, a unit vector orthogonal to
$p_e$; if $\theta_e=0$, let $r_e$ be any unit vector orthogonal to $p_e$.
The sequence $p_e\cos(j\theta_e)+r_e\sin(j\theta_e)$ satisfies the same
recurrence and agrees with $\ell_j$ for $j=0,1$, so it equals $\ell_j$ for
all $j$. The formula for $E(q)$ follows from \eqref{eq:energy}, and
$\abs{y(e)}^2=1-\cos^2\theta_e$ by \Cref{lem:quat}(ii).
\end{proof}

\Needspace{7\baselineskip}
The next lemma bounds $\nu(q)$ in terms of the angles $\theta_e$.

\begin{lemma}\label{lem:index}
Let $q$ be a balanced labelling with $E(q)<\frac12$, and let $\theta_e$,
$e\in E$, be the angles of \Cref{lem:shape}. Then
\[
  \nu(q)\le3n+2\sum_{e\in E}\floor{N\theta_e/\pi}.
\]
\end{lemma}

\begin{proof}
Let $T_0$ be the space of all $h\in T_qM$ with $h_v=0$ for every $v\in V$.
It has codimension $3n$ in $T_qM$. If $Q_q\le0$ on a subspace $X$ of $T_qM$,
then $Q_q\le0$ on $X\cap T_0$ and $\dim(X\cap T_0)\ge\dim X-3n$. It
therefore suffices to show that the restriction of $Q_q$ to $T_0$ has
exactly $2\sum_e\floor{N\theta_e/\pi}$ nonpositive eigenvalues.

For $h\in T_0$ the labels of $h$ along an edge $e$ are $0$, $h_{x_{e,1}}$,
\dots, $h_{x_{e,N-1}}$, $0$. Hence $Q_q(h)=\sum_{e\in E}Q_e(h)$ by
\eqref{eq:Q} and \Cref{lem:shape}, where, with $h_j=h_{x_{e,j}}$,
\[
  Q_e(h)=2\cos\theta_e\sum_{j=1}^{N-1}\abs{h_j}^2
  -2\sum_{j=1}^{N-2}h_j\cdot h_{j+1}.
\]
Fix $e$, write $\theta=\theta_e$, $p=p_e$, $r=r_e$, and let $\Pi$ be the
orthogonal complement of the plane spanned by $p$ and $r$. The orthogonal
complement of $\ell_{e,j}$ is spanned by the unit vector
$\tau_j=-p\sin(j\theta)+r\cos(j\theta)$ and by $\Pi$. We write
$h_j=z_j\tau_j+w_j$ with $z_j\in\R$ and $w_j\in\Pi$. As
$\tau_j\cdot\tau_{j+1}=\cos\theta$,
\[
  Q_e(h)=\cos\theta\sum_{j=0}^{N-1}(z_{j+1}-z_j)^2
  +\Bigl(2\cos\theta\sum_{j=1}^{N-1}\abs{w_j}^2
  -2\sum_{j=1}^{N-2}w_j\cdot w_{j+1}\Bigr),
\]
where $z_0=z_N=0$. The first term is positive definite in
$(z_1,\dots,z_{N-1})$, because $\cos\theta>0$. The second term is the sum
over the two coordinates of $\Pi$ of the quadratic form of the symmetric
tridiagonal matrix of order $N-1$ with diagonal entries $2\cos\theta$ and
entries $-1$ next to the diagonal. For $1\le\lambda\le N-1$ the vector with
coordinates $\sin(\lambda\pi j/N)$, $1\le j\le N-1$, is an eigenvector of
this matrix with eigenvalue $2\cos\theta-2\cos(\lambda\pi/N)$. These $N-1$
eigenvalues are distinct, so they are all the eigenvalues. The eigenvalue
with index $\lambda$ is nonpositive if and only if $\lambda\pi/N\le\theta$,
and there are $\floor{N\theta/\pi}$ such indices, because
$N\theta/\pi<N$. Hence $Q_e$ has exactly $2\floor{N\theta_e/\pi}$
nonpositive eigenvalues on the space of the $(h_1,\dots,h_{N-1})$. Since
$T_0$ is the direct sum of these spaces over $e\in E$, the claim follows.
\end{proof}

Farber uses the same splitting and sine eigenvectors in the proof of
Proposition~4 of \bothcite[-1cm]{Fa02} for a polygon on a sphere with one vertex
fixed. His functional is the negative perimeter. At the same angle the
transverse matrix in his equation~(3.4) has the opposite sign.

\Needspace{7\baselineskip}
The following proposition combines \Cref{lem:shape,lem:index} with the
bound on the energy.

\begin{proposition}\label{prop:lengths}
Let $q$ be a balanced labelling with $E(q)\le E_0$ and $\nu(q)\ge2K$, and
let $y:E\to\R^3$ be the map of \Cref{lem:flow}. Then $x=y/a$ satisfies
\eqref{eq:rotated} at every vertex of $G$, and
\[
  \sum_{e\in E}\bigl(\abs{x(e)}-1\bigr)^2<\frac{3n+1}{k}.
\]
\end{proposition}

\begin{proof}
The first assertion is \Cref{lem:flow}. By \eqref{eq:E0},
\Cref{lem:shape,lem:index} apply, and $\abs{x(e)}=\sin\theta_e/a$. From
$E(q)\le E_0$ and \Cref{lem:shape} we get
\begin{equation}\label{eq:cosbound}
  \sum_{e\in E}(1-\cos\theta_e)\le m(1-\cos a)\le\frac{ma^2}{2}.
\end{equation}
Since $\sin^2\theta=(1-\cos\theta)(1+\cos\theta)\le2(1-\cos\theta)$, this
gives
\begin{equation}\label{eq:squares}
  \sum_{e\in E}\abs{x(e)}^2\le m.
\end{equation}
By \Cref{lem:index}, $2km\le3n+(2N/\pi)\sum_e\theta_e$, and as
$km\pi/N=ma$,
\[
  \sum_{e\in E}\theta_e\ge ma-\frac{3n\pi}{2N}.
\]
For $0\le\theta<\pi/3$ we have $\sin\theta\ge\theta\cos\theta$, hence
$\theta-\sin\theta\le\theta(1-\cos\theta)\le2(1-\cos\theta)$. With
\eqref{eq:cosbound} we obtain
$\sum_e\sin\theta_e\ge ma-3n\pi/(2N)-ma^2$, and since $Na=k\pi$,
\begin{equation}\label{eq:sum}
  \sum_{e\in E}\abs{x(e)}\ge m-\frac{3n}{2k}-ma.
\end{equation}
By \eqref{eq:squares} and \eqref{eq:sum},
\begin{align*}
  \sum_{e\in E}\bigl(\abs{x(e)}-1\bigr)^2
  &=\sum_{e\in E}\abs{x(e)}^2-2\sum_{e\in E}\abs{x(e)}+m\\
  &\le\frac{3n}{k}+2ma=\frac{3n}{k}+\frac{\pi}{8k}<\frac{3n+1}{k}.\qedhere
\end{align*}
\end{proof}

\Needspace{8\baselineskip}
\section{A family of labellings}\label{sec:family}

Let $U=\{q\in M:E(q)<1\}$. For $q\in U$ every summand of \eqref{eq:energy}
is less than $1$, so that $\ell_{e,j}\cdot\ell_{e,j+1}>0$ for all $e$ and
$j$.

\subsection{The closed curve of a labelling}

For unit quaternions $p$, $r$ with $p\cdot r>0$ and for $\tau\in[0,1]$ let
\[
  \sigma(p,r;\tau)=\frac{p\sin((1-\tau)a)+r\sin(\tau a)}
  {\abs{p\sin((1-\tau)a)+r\sin(\tau a)}}.
\]
The two coefficients are nonnegative and do not vanish together, so the
square of the norm in the denominator is at least
$\sin^2((1-\tau)a)+\sin^2(\tau a)>0$. Thus $\sigma$ is continuous, and
$\sigma(p,r;0)=p$, $\sigma(p,r;1)=r$. If $p\cdot r=\cos a$, then
$r=p\cos a+r'\sin a$ for a unit vector $r'$ orthogonal to $p$, and
\begin{equation}\label{eq:sigma}
  \sigma(p,r;\tau)=p\cos(\tau a)+r'\sin(\tau a),
\end{equation}
because $\sin((1-\tau)a)+\sin(\tau a)\cos a=\sin a\cos(\tau a)$.

For $q\in U$ and an edge $e$ of $G$ from $v$ to $w$ we define a curve
$\lambda_{q,e}:[0,2]\to S^3$ from $q_v$ to $q_w$ by
\[
  \lambda_{q,e}(t)=
  \begin{cases}
  \sigma(\ell_{e,j},\ell_{e,j+1};Nt-j)&\text{if }\tfrac jN\le t\le\tfrac{j+1}N,\ 0\le j\le N-1,\\
  U_e^{2-t}q_w&\text{if }1\le t\le2.
  \end{cases}
\]
The definitions agree at the common points, since
$\ell_{e,N}=U_eq_w=U_e^1q_w$. Let $\TT=\R/2L\Z$, and let
$w_q:\TT\to S^3$ be the closed curve with
\[
  w_q(2(i-1)+t)=\lambda_{q,e_i}(t)\qquad(1\le i\le L,\ 0\le t\le2).
\]
It is well defined because the head of each edge of the walk $W$ is the
tail of the next one. The point $w_q(t)$ depends continuously on
$(q,t)\in U\times\TT$, and we obtain a continuous map
\[
  \Phi:U\times\TT^K\to(S^3)^K,\qquad
  \Phi(q,t_1,\dots,t_K)=\bigl(w_q(t_1),\dots,w_q(t_K)\bigr).
\]

Labellings by elements of $\mathrm{SU}(2)$ with distinct labels at adjacent
vertices are studied by Crowley, Dorpalen-Barry, Henriques and Proudfoot
\bothcite[-0.8cm]{CDHP25}. On an even cycle they negate alternate labels and
join consecutive labels by shortest arcs of great circles (Remark~1.12).
Take $G$ to be a cycle, $W$ a single traversal and $\varphi_e=0$ for every
edge. For $q\in U$, adjacent labels on $G_N$ have positive inner product,
so negating alternate labels makes adjacent labels distinct. Applied to
this new labelling, their construction recovers $w_q$ up to
reparametrisation and deletion of constant intervals.

\subsection{The family}

Let $B=E\times\{0,1,\dots,k-1\}$, a set with $K$ elements, and let
$P=(S^2)^B$. For $u=(u_\beta)_{\beta\in B}\in P$ we define a labelling
$\iota(u)$ by $\iota(u)_v=1$ for $v\in V$ and
\begin{multline*}
  \iota(u)_{x_{e,j}}=(-1)^b\cos\bigl((j-bN/k)a\bigr)
  +u_{(e,b)}\sin\bigl((j-bN/k)a\bigr)\\
  \text{for }bN/k\le j\le(b+1)N/k,
\end{multline*}
where $e\in E$, $0\le b\le k-1$ and $1\le j\le N-1$. The number
$N/k=16mk$ is an integer and $(N/k)a=\pi$, so for $j=(b+1)N/k$ the formulas
for $b$ and $b+1$ both give $(-1)^{b+1}$. The same formula gives the labels
along $e$ for $j=0$ and $j=N$: they are $1$ and $(-1)^k=1=U_e1$, because
$k$ is even. Thus the labels along $e$ run through $k$ semicircles, the
semicircle with index $b$ leading from $(-1)^b$ to $(-1)^{b+1}$ through
$u_{(e,b)}$, and consecutive labels enclose the angle $a$. The map
$\iota:P\to M$ is continuous, and
\begin{equation}\label{eq:family-energy}
  E(\iota(u))=E_0\qquad(u\in P).
\end{equation}
In particular $\iota(P)\subset U$. For $\varepsilon\in\{1,-1\}$ let
\[
  \chi_\varepsilon:S^2\times(0,\pi)\to S^3,\qquad
  \chi_\varepsilon(u,s)=\varepsilon\cos s+u\sin s.
\]
By \eqref{eq:sigma}, the curve of $\iota(u)$ along $e$ is
\begin{equation}\label{eq:family-curve}
  \lambda_{\iota(u),e}(t)=\chi_{(-1)^b}\bigl(u_{(e,b)},\pi(kt-b)\bigr)
  \qquad\text{for }b/k<t<(b+1)/k,
\end{equation}
it takes the values $1$ or $-1$ at the times $t=b/k$, $0\le b\le k$, and
$\lambda_{\iota(u),e}(t)=U_e^{2-t}1=1$ for $1\le t\le2$.

\Needspace{4\baselineskip}
Closed curves that run through an even number of semicircles between a point of a sphere and its antipode, with independent directions, are the values of the maps $f_l$ with odd $l$ in Section~4.2 of Stegemeyer \bothcite[-1.0cm]{St25}, which give rise to completing manifolds for the critical manifolds of the energy of closed curves on the sphere.

Let $\Psi:P\times\TT^K\to(S^3)^K$ be the map
$\Psi(u,t)=\Phi(\iota(u),t)$. Its domain and its target are compact
connected smooth manifolds of dimension $3K$. We orient $S^2$ and $S^3$,
give $\TT$ the orientation of $\R$, and give products the product
orientations. Homology is singular homology with integer coefficients. The
degree of $\Psi$ is the integer $d$ for which $\Psi_*$ maps the fundamental
class of $P\times\TT^K$ to $d$ times the fundamental class of $(S^3)^K$; see
Section~16.4 of \citep{Di08}.

\bodypassage
\Needspace{6\baselineskip}
The next lemma computes the degree of $\Psi$ up to sign.

\begin{lemma}\label{lem:degree}
The degree of $\Psi$ has absolute value $K!\prod_{e\in E}c(e)^k$. In
particular it is nonzero.
\end{lemma}

\begin{proof}
Choose pairwise distinct $v_1,\dots,v_K\in S^2$ and
$\varphi_1,\dots,\varphi_K\in(0,\pi)$, and let $y=(y_1,\dots,y_K)$ with
$y_l=\cos\varphi_l+v_l\sin\varphi_l$. We determine $\Psi^{-1}(y)$.

Let $\Psi(u,t)=y$. Since $y_l\ne\pm1$, the description of the curves
$\lambda_{\iota(u),e}$ shows that $t_l=2(i_l-1)+t'_l$ for an index $i_l$
with $1\le i_l\le L$ and a time $t'_l$ with $b_l/k<t'_l<(b_l+1)/k$ for some
$b_l\in\{0,\dots,k-1\}$. Put $\beta(l)=(e_{i_l},b_l)\in B$. By
\eqref{eq:family-curve},
\[
  y_l=(-1)^{b_l}\cos s_l+u_{\beta(l)}\sin s_l,\qquad s_l=\pi(kt'_l-b_l)\in(0,\pi).
\]
Comparing imaginary and real parts, we get $u_{\beta(l)}=v_l$, and
$s_l=\varphi_l$ if $b_l$ is even, $s_l=\pi-\varphi_l$ if $b_l$ is odd. As
the $v_l$ are distinct, the map $\beta:\{1,\dots,K\}\to B$ is injective,
hence bijective. Conversely, for a bijection $\beta$ and a choice, for
every $l$, of an index $i_l$ such that $e_{i_l}$ is the edge of $\beta(l)$,
these equations determine exactly one point $(u,t)$ of $\Psi^{-1}(y)$. The
edge $e$ equals $e_i$ for $c(e)$ indices $i$ and occurs in $k$ elements of
$B$. Therefore $\Psi^{-1}(y)$ has $K!\prod_{e}c(e)^k$ elements.

Near a point of $\Psi^{-1}(y)$ with the data $\beta$, $i_l$, $b_l$, the map
$\Psi$ is, by \eqref{eq:family-curve},
\[
  \Psi(u,t)=\bigl(\chi_{\varepsilon_l}(u_{\beta(l)},\pi k(t_l-2(i_l-1))-\pi b_l)
  \bigr)_{1\le l\le K},\qquad\varepsilon_l=(-1)^{b_l}.
\]
It is the composition of the map
$(u,t)\mapsto\bigl((u_{\beta(l)},\pi k(t_l-2(i_l-1))-\pi b_l)\bigr)_l$ to
$(S^2\times(0,\pi))^K$ with the product of the maps $\chi_{\varepsilon_l}$.
The first map permutes the $2K$ factors of the product $P\times\TT^K$ in
such a way that the $K$ factors $\TT$ keep their order, and applies an
increasing affine function to each coordinate $t_l$. Every interchange involves a factor
of even dimension, so this map preserves the product orientations. Each $\chi_\varepsilon$ is a diffeomorphism onto
$S^3\setminus\{1,-1\}$, and $\chi_{-1}=\rho\circ\chi_1$ for the reflection
$\rho(p)=-\bar p$ of $S^3$ in the hyperplane $\R^3$. Hence there is a sign
$\eta\in\{1,-1\}$ such that the Jacobian determinant of $\chi_\varepsilon$
in oriented charts has the sign $\eta\varepsilon$ everywhere. It follows
that $\Psi$ is smooth near the point with invertible differential, and
that its Jacobian determinant in oriented charts has the sign
\[
  \prod_{l=1}^K\eta\varepsilon_l=\eta^K\prod_{(e,b)\in B}(-1)^b,
\]
which is the same for all points of $\Psi^{-1}(y)$. By Section~16.4 of
\citep{Di08}, if a point has finitely many preimages under a map between
compact connected oriented manifolds of the same dimension, then the degree
of the map is the sum of its local degrees at these preimages, and by
Remark~(16.4.2) there the local degree at a point near which the map is
continuously differentiable with invertible differential is the sign of the
Jacobian determinant in oriented charts. The degree of $\Psi$ is therefore
the common sign times the number of elements of $\Psi^{-1}(y)$.
\end{proof}

The following lemma expresses the nonvanishing of the degree in the
homology of the subsets of $U$ that contain the family.

\begin{lemma}\label{lem:class}
Let $Z$ be a subset of $U$ that contains $\iota(P)$. Then $H_{2K}(Z)\ne0$.
\end{lemma}

\begin{proof}
Let $z_P\in H_{2K}(P)$ and $z_\TT\in H_K(\TT^K)$ be fundamental classes. The
homology product $z_P\times z_\TT$ is a fundamental class of $P\times\TT^K$
\citep[Section~16.4]{Di08}. The map $\Psi$ is the composition of
$\iota\times\id:P\times\TT^K\to Z\times\TT^K$ with the restriction of
$\Phi$ to $Z\times\TT^K$, and the homology product is natural
\citep[9.8.1]{Di08}:
\[
  \Psi_*(z_P\times z_\TT)=\Phi_*\bigl(\iota_*(z_P)\times z_\TT\bigr).
\]
If $H_{2K}(Z)=0$, then $\iota_*(z_P)=0$, the right side vanishes, and the
degree of $\Psi$ is zero. This contradicts \Cref{lem:degree}.
\end{proof}

\Needspace{8\baselineskip}
\section{A critical point of large index}\label{sec:morse}

A \emph{Morse function} on $M$ is a smooth function all of whose critical
points are nondegenerate. The \emph{index} of a nondegenerate critical point
is the number of negative eigenvalues of the Hessian. For a smooth function
$f$ on $M$ and $c\in\R$ we write $M^c=\{q\in M:f(q)\le c\}$. The manifold
$M$ is compact. If the interval $[c,c']$ contains no critical value of $f$,
then $M^{c'}$ is diffeomorphic to $M^c$ \citep[Theorem~2.1.7]{AD14}. If $q$
is a
nondegenerate critical point of index $\mu$ with $f(q)=\alpha$, and for
some $\varepsilon_0>0$ it is the only critical point of $f$ with value in
$[\alpha-\varepsilon_0,\alpha+\varepsilon_0]$, then for every sufficiently
small $\varepsilon>0$ the set $M^{\alpha+\varepsilon}$ has the homotopy type
of $M^{\alpha-\varepsilon}$ with a cell of dimension $\mu$ attached
\citep[Theorem~2.1.11]{AD14}.

\Needspace{5\baselineskip}
The following lemma is the consequence of these two theorems that we need.

\begin{lemma}\label{lem:morse}
Let $f$ be a Morse function on $M$ whose critical points have pairwise
distinct values, let $c$ be a regular value of $f$, and let $d\ge0$ be an
integer. If $H_d(M^c)\ne0$, then $f$ has
a critical point of index $d$ in $M^c$.
\end{lemma}

\begin{proof}
The critical points are isolated \citep[Corollary~1.3.2]{AD14}, hence
finite by compactness. Write $\alpha_1<\dots<\alpha_r$ for the critical
values below $c$. They include the minimum since $M^c\ne\varnothing$ and
$c$ is regular. Choose $c_0<\alpha_1<c_1<\dots<\alpha_r<c_r=c$.
If none of these critical points has index $d$, we show inductively that
$H_d(M^{c_i})=0$, a contradiction for $i=r$. Indeed $M^{c_0}$ is empty.
At $\alpha_i$ the index is $\mu\ne d$. By the two theorems above, applied
just below and above $\alpha_i$ and on the intervening regular intervals,
$M^{c_i}$ has the homotopy type of $X\cup D^\mu$ for $X=M^{c_{i-1}}$,
with one $\mu$-cell attached. The inclusion
of $S^{\mu-1}$ in $D^\mu$ is a cofibration
\citep[Example~(5.1.4)]{Di08}, so the characteristic map of the cell
induces an isomorphism $H_d(D^\mu,S^{\mu-1})\cong H_d(X\cup D^\mu,X)$
\citep[Proposition~(10.4.6)]{Di08}, and $H_d(D^\mu,S^{\mu-1})=0$ because
$d\ne\mu$ \citep[Section~10.5]{Di08}. The exact sequence of the pair
$(X\cup D^\mu,X)$ shows that $H_d(X)\to H_d(X\cup D^\mu)$ is surjective.
Therefore $H_d(M^{c_i})=0$.
\end{proof}

The next proposition provides the critical point required in
\Cref{prop:lengths}.

\begin{proposition}\label{prop:critical}
The energy $E$ has a critical point $q$ with $E(q)\le E_0$ and
$\nu(q)\ge2K$.
\end{proposition}

\begin{proof}
By Proposition~1.2.4 of \citep{AD14}, take Morse functions $g_i$ converging
to $E$ in $C^2$ on the compact submanifold $M\subset\HH^{V_N}$. As in
Section~2.2.c of \citep{AD14}, add a small constant near each critical
point, using smooth cutoffs with disjoint supports. Off these neighbourhoods
the differential of $g_i$ is bounded away from zero by compactness.

\notepassage{6}
Thus the
constants can be chosen to separate all critical values without creating
critical points or changing any critical Hessian. Taking the constants of
absolute value below $1/i$ gives Morse functions $f_i$ with
$\abs{f_i-E}<\delta_i$ for some $\delta_i\to0$. Take $i$ large enough
that $E_0+3\delta_i<1$ by \eqref{eq:E0}.

Choose a regular value $c_i$ of $f_i$ with
$E_0+\delta_i<c_i<E_0+2\delta_i$, and let $Z_i=\{q\in M:f_i(q)\le c_i\}$.
By \eqref{eq:family-energy}, $f_i<E_0+\delta_i<c_i$ on $\iota(P)$, so
$\iota(P)\subset Z_i$. On $Z_i$ we have $E<c_i+\delta_i<E_0+3\delta_i<1$,
so $Z_i\subset U$. Thus $H_{2K}(Z_i)\ne0$ by \Cref{lem:class}, and by
\Cref{lem:morse} the function $f_i$ has a critical point $q^i\in Z_i$ of
index $2K$. It is a critical point of $g_i$ at which the Hessian of $g_i$
has $2K$ negative eigenvalues, and $E(q^i)<E_0+3\delta_i$.

Pass to a subsequence with $q^i\to q$ by compactness. Then $E(q)\le E_0$
and $dE(q)=0$ by $C^2$ convergence of $g_i$ to $E$. In local coordinates
the Hessian matrices of $g_i$ at $q^i$ converge to that of $E$ at $q$.
Choose orthonormal bases for their $2K$-dimensional negative eigenspaces.
A subsequence converges to an orthonormal family on whose span the limiting
form is nonpositive. Thus $\nu(q)\ge2K$.
\end{proof}

In \Cref{prop:critical} the number $2K$ is the dimension of the family
$\iota(P)$, and $\nu(q)$ is the sum of the index and the nullity of the
critical point $q$. By a proposition of Viterbo \bothcite{Vi88}, a minimax of a $C^2$ function on a closed finite-dimensional manifold over a nonzero homology class of dimension $d$ yields a critical point whose index $i$ and nullity $n$ satisfy $i\le d\le i+n$, provided that the critical points at the minimax value are isolated.

\begin{proof}[Proof of \Cref{thm:main,thm:rot}]
\Cref{thm:main} is the case of \Cref{thm:rot} in which every $R_e$ is the
identity. By the remarks after \Cref{thm:rot}, and since a component
without edges imposes no condition, it suffices to prove \Cref{thm:rot} for
a connected bridgeless graph $G$ with $n$ vertices and $m\ge1$ edges that
is oriented as in \Cref{lem:walk}. For every even integer $k\ge2$,
\Cref{prop:critical,prop:lengths} give a map $x_k:E\to\R^3$ that satisfies
\eqref{eq:rotated} at every vertex and
\[
  \sum_{e\in E}\bigl(\abs{x_k(e)}-1\bigr)^2<\frac{3n+1}{k}.
\]
The maps $x_k$ are bounded, so a subsequence converges to a map
$x:E\to\R^3$. The equations \eqref{eq:rotated} are linear and hold for $x$,
and $\abs{x(e)}=1$ for every $e\in E$ because $(3n+1)/k$ tends to zero.
\end{proof}

\bodypassage
\Needspace{5\baselineskip}
\begingroup
\setlength{\bibsep}{0pt}

\endgroup
\end{document}